\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Squares modulo the least monomial on a curve},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries Squares modulo the least monomial on a curve}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a fixed numerical semigroup for which testing
a square modulo the smallest positive monomial is computably
enumerable complete.
The quotient is free of finite rank over the integers, and
only one coefficient of the target varies.
Selected equalities between sums of exponents impose the
addition and multiplication equations of an integer circuit.
We obtain sharp nilpotence thresholds for arbitrary and
symmetric numerical semigroups.
The construction also gives smooth quadrics in three and
four variables over the fraction field whose integral point
problem on the monomial ring is undecidable.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

Davis, Putnam, Robinson and Matiyasevich~\cite{DPR,Mat}
gave polynomial representations of computably enumerable
sets. We study how many of their operations can be carried
out by squaring a single element. A previous construction
on a curve with three monomial generators
\cite[Theorem 109.1]{Full56} first multiplies the square
by a fixed element. We allow additional generators, and we
can then test the square itself. D'Anna and Strazzanti's
numerical duplication~\cite{DS78} gives the symmetric case.
For comparison, the one quadratic equation over ordinary
integers used in the decision argument is covered by
Grunewald and Segal~\cite{GS68}.

\begin{definition}
A numerical semigroup
\(S\) is a cofinite additive submonoid of \(\mathbb N\) containing
zero. Its multiplicity \(m\) is its least positive element.
For a coefficient ring \(D\) set
\[
 A_D(S)=D[T^s:s\in S]\subseteq D[T],\qquad
 B_D(S)=A_D(S)/(T^m).
\]
Write \(\mathfrak n\subseteq B_D(S)\) for the ideal generated by
the positive powers of \(T\) that belong to \(A_D(S)\).
Write \(A(S),B(S)\) when \(D=\Z\). A proper numerical semigroup
is symmetric if, for its largest gap \(f\), exactly one of \(z,f-z\)
belongs to \(S\) for every integer \(z\).

\end{definition}

\begin{restated}{th:apery78}
Fix a computably enumerable complete set \(K_0\subseteq\mathbb N\)
and an integer \(d_0\ge1\). There exist an effective finite set of
positive integers \(H\), a bound \(m_0\), and a positive integer
\(q\in H\) with the following properties. For every \(m\ge m_0\)
let
\[
 S_m=\{0\}\cup\{m+j:j\ge0,\ j\notin H\}.
\]
For \(1\le d\le d_0\) there is a polynomial \(C_d(T)\) with
coefficients in \(\{0,1,2\}\), supported on \(H\setminus\{q\}\)
and independent of \(m\).
For \(e\in\mathbb N\), put
\[
                 R_{d,e}=T^{2m}\big(C_d(T)+2eT^q\big).
\]
The following statements are equivalent.
\begin{enumerate}
\item \(e\in K_0\).
\item \(R_{d,e}\) is a sum of \(d\) squares in \(B(S_m)\).
\item There is a solution over \(A(S_m)\) of
\[
              X_1^2+\cdots+X_d^2-T^mY=R_{d,e}.
\]
\item There is a solution over \(A(S_m)\) of
\[
              X_1^2+\cdots+X_d^2-T^mYZ=R_{d,e}.
\]
\end{enumerate}
One has \(\mathfrak n^3=0\) and \(\mathfrak n^2\ne0\).
All inputs have solutions over the normalisation \(\Z[T]\),
over \(A_D(S_m)\) for every \(\Z\subsetneq D\subseteq\Q\),
and over \(A_{\Z_p}(S_m)\) for each prime \(p\).
There is a compatible family of solutions modulo all finite
ring quotients of \(A(S_m)\) at every input.
\end{restated}

A small instance of the calculation appears in
\path{checks/check_apery78.py}. It represents \(a^2=e\)
using slots \(a,b,u,h,c\), with \(a+h=b+h=u+c=0\),
\(ab+u=0\) and \(c=e\). At \(e=9\) take the values
\(3,3,-9,-3,9\). The multiplicity is \(1347\).
The offsets for \(a,b,u\) and the auxiliary value one
are \(451,452,454,449\). The coefficient at
\(2\cdot1347+903\) in the square is
\(2(3\cdot3-9\cdot1)=0\). The input offset is \(942\)
and carries \(18\). This finite example is separate from
the fixed semigroup for the complete set.
\begin{figure}[ht]
\centering
\begin{tikzcd}[column sep=2em,row sep=1.1em]
 451+452\arrow[dr] &&454+449\arrow[dl]\\
 &903\arrow[d]&\\
 &{2(ab+u)}&
\end{tikzcd}
\caption{Two pairs of exponents contribute to the same
coefficient. The factor of two counts both orders.}
\end{figure}

\begin{restated}{th:symmetric78}
The following two bounds on the nilpotent ideal are sharp.
\begin{enumerate}
\item For numerical semigroups with \(\mathfrak n^2=0\),
solvability of an arbitrary univariate polynomial over \(B(S)\)
is decidable. At \(\mathfrak n^3=0\) testing a square alone
can be computably enumerable complete.
\item For symmetric numerical semigroups with
\(\mathfrak n^3=0\), the univariate problem over \(B(S)\)
is decidable. There are effective symmetric examples with
\(\mathfrak n^4=0\), \(\mathfrak n^3\ne0\), having all the
hardness and local conclusions of Theorem~\ref{th:apery78},
with the multiplicity and the target exponents doubled.
\end{enumerate}
In both decidability statements, membership in the sums
of any given positive number of squares is also decidable,
uniformly in the number and the semigroup.
\end{restated}

In the symmetric version of this small calculation the
multiplicity is \(2694\). Products of two odd monomials
vanish modulo the smallest positive
monomial. The original calculation can therefore be read
on the even monomials.
The result concerns ring coefficients. Specialising the
indeterminate at an integer always gives a soluble equation.
\section[Monic squares on monomial curves]{Monic squares and the nilpotence index on monomial curves}
\label{sec:apery78}

We use commutative rings with identity. A numerical semigroup
\(S\) is a cofinite additive submonoid of \(\mathbb N\) containing
zero. Its multiplicity \(m\) is its least positive element.
For a coefficient ring \(D\) set
\[
 A_D(S)=D[T^s:s\in S]\subseteq D[T],\qquad
 B_D(S)=A_D(S)/(T^m).
\]
Write \(\mathfrak n\subseteq B_D(S)\) for the ideal generated by
the positive powers of \(T\) that belong to \(A_D(S)\).
Write \(A(S),B(S)\) when \(D=\Z\). A proper numerical semigroup
is symmetric if, for its largest gap \(f\), exactly one of \(z,f-z\)
belongs to \(S\) for every integer \(z\).

The quadratic congruences of Theorem~109.1 of~\cite{Full56} use a
multiplier on the square. We allow more monomial generators,
remove that multiplier and use the smallest positive exponent
as modulus. We give a sharp threshold for the resulting
one-variable problem on the quotient.

\begin{theorem}\label{th:apery78}
Fix a computably enumerable complete set \(K_0\subseteq\mathbb N\)
and an integer \(d_0\ge1\). There exist an effective finite set of
positive integers \(H\), a bound \(m_0\), and a positive integer
\(q\in H\) with the following properties. For every \(m\ge m_0\)
let
\[
 S_m=\{0\}\cup\{m+j:j\ge0,\ j\notin H\}.
\]
For \(1\le d\le d_0\) there is a polynomial \(C_d(T)\) with
coefficients in \(\{0,1,2\}\), supported on \(H\setminus\{q\}\)
and independent of \(m\).
For \(e\in\mathbb N\), put
\[
                 R_{d,e}=T^{2m}\big(C_d(T)+2eT^q\big).
\]
The following statements are equivalent.
\begin{enumerate}
\item \(e\in K_0\).
\item \(R_{d,e}\) is a sum of \(d\) squares in \(B(S_m)\).
\item There is a solution over \(A(S_m)\) of
\begin{equation}\label{eq:apery78}
              X_1^2+\cdots+X_d^2-T^mY=R_{d,e}.
\end{equation}
\item There is a solution over \(A(S_m)\) of
\begin{equation}\label{eq:rank78}
              X_1^2+\cdots+X_d^2-T^mYZ=R_{d,e}.
\end{equation}
\end{enumerate}
One has \(\mathfrak n^3=0\) and \(\mathfrak n^2\ne0\).
All inputs have solutions over the normalisation \(\Z[T]\),
over \(A_D(S_m)\) for every \(\Z\subsetneq D\subseteq\Q\),
and over \(A_{\Z_p}(S_m)\) for each prime \(p\).
There is a compatible family of solutions modulo all finite
ring quotients of \(A(S_m)\) at every input.
\end{theorem}

In particular, testing a single square in a fixed ring free of
finite rank over \(\Z\) is computably enumerable complete.
With \(d_0=3\) we obtain equations in three and four variables
on one fixed domain in two ways. The linear last variable in
\eqref{eq:apery78} gives an affine space over \(\Q(T)\).
Equation~\eqref{eq:rank78} gives smooth geometrically integral
quadrics of full rank for \(d=1,2\). Indeed the right hand side
is nonzero, the quadratic form is nonsingular and a product of
two affine linear forms would have quadratic rank at most two.

The coefficient \(T^m\) is essential to this formulation.
Evaluation at \(T=0\) is a retraction to \(\Z\), so the same
rings with only rational integer coefficients retain the ordinary
integer existence problem in each number of variables.

\subsection{An integer circuit with local solutions}

Use the representation theorem of Davis, Putnam, Robinson and
Matiyasevich~\cite{DPR,Mat} to fix \(P\in\Z[e,\mathbf u]\)
representing \(K_0\) over the integers. Take \(P\) times
\[
              \sum_{j=1}^4 w_j^2+(4x-2)^2-1 .
\]
The second factor is positive over the integers.
It has a zero over every proper overring of \(\Z\) inside
\(\Q\). Indeed such a ring contains \(1/l\) for some prime
\(l\), by B\'ezout. Take \(x\in\Z[1/l]\) with
\(|4x-2|<1\) and apply Lagrange's four-square theorem after
clearing a square denominator. It also vanishes over every
\(\Z_p\). At \(x=0\) use four squares for a nonnegative
integer congruent to \(-3\bmod p^j\) at every precision \(j\)
and use compactness. This alteration will ensure all the local
assertions even on negative inputs.

Represent the product equation by a finite circuit. Copy each
occurrence of an integer into a distinct slot. We use only
the following constraints, with the displayed slots distinct
within each row:
\begin{equation}\label{eq:gates78}
    x_i=\gamma,\qquad
    x_i+x_j=0,\qquad x_i+x_j+x_k=0,\qquad x_i x_j+x_k=0,
\end{equation}
where \(\gamma\in\{0,1,e\}\).
There is exactly one pin to \(e\), and each slot belongs
to at most one multiplication row. For equality impose two
successive negations using a fresh slot. In this way connect
the copies, reverse output signs at addition and multiplication,
and build every integer constant from zero and one. These
transformations preserve solvability over any ring with identity.

\subsection{Making the desired products coincide}

Give the slots independent formal labels \(r_i\) in a free
abelian group. Adjoin independent labels \(o_1,\ldots,o_{d_0}\).
For each linear row \(g\) other than a pin introduce an independent
label \(b_g\), and for each slot \(i\) in that row introduce
an auxiliary label \(b_g-r_i\). For a multiplication row
\(x_i x_j+x_k=0\), introduce the single auxiliary label
\(r_i+r_j-r_k\). Write \(\mathcal L\) for the finite list
of all slot, frame \(o_\nu\), and auxiliary labels. The
\(b_g\) themselves are outside this list.

\begin{lemma}\label{lem:sums78}
The labels in \(\mathcal L\) are distinct. Among unordered sums
of two of them, allowing repetitions, the representations
listed below exhaust each of the specified sums.
\begin{enumerate}
\item A sum involving \(o_\nu\) has a unique representation.
\item \(b_g\) has just the representations
\(r_i+(b_g-r_i)\) for slots in row \(g\).
\item For a multiplication row, \(r_i+r_j\) has just the
two representations
\[
             r_i+r_j,\qquad r_k+(r_i+r_j-r_k).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Independence of the \(o_\nu\) isolates each frame entry.
The coefficient of \(b_g\) forces one of its auxiliary
labels, and the remaining summand must be the indicated
slot. In a sum of two multiplication auxiliaries a negative
slot coefficient remains, since the triples are disjoint.
In a sum of one such auxiliary and a slot the negative
coefficient disappears only by adding the output slot.
These observations also give distinctness.
\end{proof}

Replace all formal labels by integers preserving all
equalities and inequalities of the form \(v=w\) or
\(v+w=v'+w'\) on the list. Here inequalities mean
non-equalities. For example send successive basis elements
to successive powers of ten. The coefficients of a difference
of pair sums have absolute value at most four, so inspection
modulo ten and division by ten prove that no false equality is
introduced. Translate all list entries by one large integer.
The row sums translate by twice that integer. We can therefore
assume the labels lie in \([L,R]\), where \(L>0,\ 3L>2R\).
Write \(\mathcal J\) for the set of integer labels, and
\(\mathcal P\) for the following set of pair sums:
\begin{itemize}
\item all sums with a frame label, except \(o_1+r_i\)
for an unpinned slot \(i\),
\item the translated sums for the linear rows and the
multiplication rows of the lemma.
\end{itemize}
The descriptions in the lemma still hold after translation.

Assign to each label \(j\in\mathcal J\) a vector \(v_j\in\Z^d\)
and write
\[
     A_s(v)=\sum_{\substack{i,j\in\mathcal J\\i+j=s}}
                                      v_i\cdot v_j .
\]
This sum counts ordered pairs. We prescribe values \(c_s\)
of \(A_s(v)\) only at \(s\in\mathcal P\).
For the frame prescribe length squared one for \(\nu\le d\),
zero for the remaining indices, and all off-diagonal inner
products zero. For an auxiliary prescribe inner product one
with the first frame vector and zero with all the others.
For each slot prescribe zero against every frame vector
except the first. Against the first prescribe \(\gamma\)
only if the slot is pinned. Use twice each prescribed
off-diagonal inner product as \(c_s\), and the actual
square value on a diagonal. At each linear or multiplication
row prescribe zero.

The first \(d\) frame vectors then form an orthonormal basis
over \(\Q\). In particular every auxiliary is the first
basis vector and every slot vector is an integer multiple
of it, the integer being its inner product with that vector.
The row coefficients are twice the left sides in
\eqref{eq:gates78} for these integers. Conversely use the
standard basis, with additional frame vectors zero, to
realise any solution of the circuit. This converse needs
no hypothesis on the coefficient ring.
The values \(c_s\) are all zero, one or two, except at the
sum \(q\) for the input pin, where \(c_q=2e\).

\subsection{The quotient by the smallest monomial}

Take \(m>2R\) and set
\[
        H=\big(\{1,\ldots,2R-L\}\setminus\mathcal J\big)
                      \cup\mathcal P,\qquad
        C_d(T)=\sum_{s\in\mathcal P\setminus\{q\}}c_s T^s .
\]
The two sets in this union are disjoint by \(3L>2R\).
No label belongs to \(H\), since \(2L>R\).
All exponents at least \(2m\) belong to \(S_m\), so it
is a semigroup of multiplicity \(m\).
Its conductor, the least integer above which all exponents
including that integer belong to the semigroup, is just
\(m+1+\max H\).

For a general numerical semigroup the Ap\'ery set
\(\operatorname{Ap}(S,m)=S\setminus(m+S)\) contains exactly
the least element in each residue class modulo \(m\). The
corresponding monomials are a basis for \(B_D(S)\) over
\(D\). Products add exponents if the sum is in this set,
and give zero otherwise. Here the list of exponents is
\[
   0,\qquad m+j\quad(0<j<m,\ j\notin H),\qquad
               2m+j\quad(j\in H).
\]
It follows at once that \(\mathfrak n^3=0\).
The sum \(o_1+o_1\) gives a nonzero product.

\begin{proof}[Proof of Theorem~\ref{th:apery78}]
All constant terms in an integral solution of the sum of squares
problem vanish because their squares sum to zero. Any two positive
exponents contributing to \(2m+s\), \(s\in\mathcal P\), must
therefore be \(m+i,m+j\), with \(i+j=s\). The smallest possible
positive offset is at least \(L\). It follows that both offsets
are at most \(2R-L\), hence both are labels. The coefficients
of the \(d\) unknowns at each label form the vector \(v_i\).
Thus the equations \(A_s(v)=c_s\) are forced. The same reasoning
shows that products of two positive monomials cannot land at
a hole in the lower interval \(1,\ldots,2R-L\), since
\(i+j\ge2L>2R-L\).

Conversely take the vector solution just constructed. Give the
unknowns exactly its coefficients at \(m+i\) and zero coefficients
elsewhere. The preceding calculation shows that their sum of squares
in the quotient is exactly the prescribed element. This also works
for vectors obtained from a solution over another coefficient ring.

Reduction modulo \(T^m\) and lifting representatives prove
the equivalence of (ii) and (iii). For (iv) one may take \(Z=1\),
and in reverse use \(YZ\) for \(Y\).
The normalisation is \(\Z[T]\), since \(T\) is integral
over \(A(S_m)\), the fraction fields agree by cofiniteness,
and \(\Z[T]\) is integrally closed. There we may set every
\(X_i=0\) and take \(Y=-R_{d,e}/T^m\).
The local solutions of the circuit give the other assertions
over coefficient rings. To see compatibility in the last
one, choose the circuit solutions once in each \(\Z_p\), hence
over \(\widehat\Z=\prod_p\Z_p\). The constructed polynomials
have bounded support, and the quotient defining \(Y\) is
obtained by a shift of exponents. Every finite quotient of
\(A(S_m)\) has some positive characteristic \(n\). Reduce
the coefficients modulo \(n\) before mapping to that quotient.
These choices commute with all quotient maps.
\end{proof}

The construction can use multiplicity polynomial in the
length of a supplied circuit. Indeed form the list of all
nonzero differences of labels and of pair sums before
specialising them. For \(N\) labels there are \(O(N^4)\)
such linear forms. Give the independent variables integer
values successively. When assigning the last variable of a
form with nonzero coefficient, avoid its single forbidden
value. The interval from zero to the number of forms suffices.
The labels are now \(O(N^4)\) in absolute value, and a common
translation of this same order ensures \(3L>2R\).
Thus the entire multiplication table of the quotient,
even written out densely, can be produced in polynomial
time in the number of slots and frame vectors.

\subsection{Symmetry and the lower thresholds}

\begin{theorem}\label{th:symmetric78}
The following two bounds on the nilpotent ideal are sharp.
\begin{enumerate}
\item For numerical semigroups with \(\mathfrak n^2=0\),
solvability of an arbitrary univariate polynomial over \(B(S)\)
is decidable. At \(\mathfrak n^3=0\) testing a square alone
can be computably enumerable complete.
\item For symmetric numerical semigroups with
\(\mathfrak n^3=0\), the univariate problem over \(B(S)\)
is decidable. There are effective symmetric examples with
\(\mathfrak n^4=0\), \(\mathfrak n^3\ne0\), having all the
hardness and local conclusions of Theorem~\ref{th:apery78},
with the multiplicity and the target exponents doubled.
\end{enumerate}
In both decidability statements, membership in the sums
of any given positive number of squares is also decidable,
uniformly in the number and the semigroup.
\end{theorem}

\begin{proof}
Write \(B=B(S)=\Z\oplus\mathfrak n\). For symmetric \(S\)
with largest gap \(f\), the Ap\'ery exponents pair under
\(u\mapsto f+m-u\). Indeed \(u\in S\), \(u-m\notin S\)
are exactly the conditions that \(f+m-u\in S\),
\(f-u\notin S\). Thus the coefficient of \(T^{f+m}\)
in a product gives a perfect pairing over \(\Z\), and
over any field after base change. If \(\mathfrak n^3=0\),
every nonzero product of two positive basis monomials
must have this top exponent. Otherwise the complementary
positive exponent would give a nonzero triple product.
Consequently \(\mathfrak n^2\) has rank at most one and
is supported only at the top. The rank-zero case also
covers the first part without symmetry.

For \(P\in B[X]\) write \(P_0\in\Z[X]\) for its scalar
part. For \(a\in\Z,\ w\in\mathfrak n\) we have
\[
 P(a+w)=P(a)+P'(a)w+\tfrac12 P_0''(a)w^2 .
\]
If \(P_0\ne0\) enumerate its integer roots \(a\).
For each \(a\), coefficient comparison gives linear integer
equations and at most one quadratic integer equation.
Solve the linear system by Smith reduction and apply the
algorithm for one quadratic equation in integers
\cite{GS68} to the resulting affine lattice.
If \(P_0=0\), first project \(P\) to
\((\mathfrak n/\mathfrak n^2)[X]\). This quotient is free
by the monomial description. A nonzero coordinate polynomial
again gives a finite list for \(a\), and now only linear
conditions on \(w\) remain. If the projection vanishes
identically, \(P(a+w)=P(a)\) and we need only common integer
roots of finitely many univariate polynomials, allowing the
case in which they all vanish identically.
For a given sum of squares target its constant coefficient
bounds each scalar part. For each choice the equations are
again linear except for at most the top one. This proves
the positive decision statements, including \(S=\mathbb N\)
where \(B=\Z\).

For the second hardness assertion use numerical duplication
with the canonical ideal, as in D'Anna and
Strazzanti~\cite{DS78}. We include the quotient argument.
Take \(S=S_m\) as in Theorem~\ref{th:apery78} and let
\(f=\max(\mathbb N\setminus S)\). Set
\[
 E=\{z\in\Z:f-z\notin S\},\qquad
 S'=2S\cup(b+2E)
\]
where \(b\) is any odd integer larger than \(f+m\).
We have \(0\in E\subseteq\mathbb N\), \(S+E\subseteq E\)
and \(b+E+E\subseteq S\). Thus \(S'\) is a numerical
semigroup of multiplicity \(2m\). The integer \(2f+b\)
is its largest gap and the symmetry assertion follows
from \(z\in S\) if and only if \(f-z\notin E\).

The even Ap\'ery exponents of \(S'\) are twice those of \(S\).
The product of any two odd basis monomials is zero in the
quotient since \(b+E+E-m\subset S\).
Consequently the even part is a subring isomorphic to
\(B_D(S)\) and projection to it is a ring retraction.
All the equivalences for sums of squares follow by inclusion
and retraction. Lifting representatives and replacing
\(T\) by \(T^2\) give the remaining claims about the equations
over the domain and their local solutions. Every product of
four positive monomials vanishes, since it has either two
odd factors or three even factors. A nonzero product of two
positive even monomials exists. Its complement to the top
is an odd basis monomial by symmetry, giving a nonzero
product of three. The first hardness assertion is already
Theorem~\ref{th:apery78}.
\end{proof}

\subsection{Number field coefficients}

\begin{corollary}\label{cor:aperyfields78}
For each fixed number field \(K\) one can take a common
semigroup as above for ranks \(1\le d\le4\), using a diagonal
integral form \(Q_d\) of rank \(d\) in place of the sum of
squares. Its first entry is one. The equivalences of
Theorem~\ref{th:apery78} hold over every order in \(K\)
and every unital subring of \(\mathcal O_K\), with one
coefficient varying as \(2e\). This holds also after the
symmetric duplication. The construction is effective given
an integer definition over \(\mathcal O_K\).
\end{corollary}
\begin{proof}
By Koymans and Pagano~\cite[Theorem 1.2]{KP22} the integers
are Diophantine over \(\mathcal O_K\). As in the proof of
Theorem~113.1 of~\cite{Full56}, apply this to the integer witnesses of
DPRM and expand coefficients and unknowns in an integral basis.
Use the integer multiplication table for that basis. The
result is an integer circuit with ordinary integer witnesses
on affirmative inputs. Any solution of this expanded system
in \(\mathcal O_K\) gives a solution of the original system
by summing the coordinates against the basis. This implication
uses ring operations alone. Use this circuit directly,
omitting the extra four-square factor.

Choose an odd prime \(l\) with an embedding
\(K\hookrightarrow\Q_l\) as in the proof of
Theorem~113.1 of~\cite{Full56}, and \(a\) nonsquare modulo \(l\). Use
the first \(d\) coefficients of
\(\langle1,-a,-l,al\rangle\), anisotropic over \(\Q_l\)
by reduction modulo \(l\) of a primitive zero, first on
the initial pair and then on the other pair. It is therefore
anisotropic over \(K\). Replace inner products by the
associated diagonal pairings and prescribe the first \(d\)
frame squares to be the respective diagonal coefficients.
The constant vectors vanish by anisotropy. The frame spans
\(K^d\), and each slot is a multiple of the first frame
vector by an element of \(\mathcal O_K\), since its first
pairing is integral and the first diagonal coefficient is one.
The remaining tests recover the circuit unchanged. The
standard basis still lifts the integer solutions. The new
fixed target coefficients need no sign restriction.
For \(d=1\) the test is still the monic square equation.
\end{proof}

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}